\documentclass[11pt]{amsart}
\IfFileExists{lmodern.sty}%
  {\usepackage[T1]{fontenc}\usepackage{lmodern}\usepackage{microtype}}%
  {\usepackage[expansion=false]{microtype}}
\usepackage{amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={An irrationality measure for Catalan's constant below 239},pdfauthor={Sean Litsey}}

\newcommand{\FormalizationURL}{https://github.com/slitsey/catalan-irrationality-measure}
\newcommand{\FormalizationLink}{\url{\FormalizationURL}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\cA}{\mathcal A}
\newcommand{\cL}{\mathcal L}
\newcommand{\cD}{\mathcal D}
\newcommand{\cK}{\mathcal K}
\newcommand{\cH}{\mathcal H}
\newcommand{\Det}{\mathsf D}
\newcommand{\lean}[1]{\nolinkurl{#1}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\sq}{\sqrt{\tau^2-1}}

\begin{document}

\title[An irrationality measure for Catalan's constant]{An irrationality measure for Catalan's constant below 239}

\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}

\date{December 10, 2026}



\begin{abstract}
Let $G=\sum_{j\ge0}(-1)^j(2j+1)^{-2}$ be Catalan's constant. We prove that $|G-a/b|>b^{-238.9791}$ for all
integers $a$ and all sufficiently large integers $b$. Hence the irrationality exponent of $G$ is at most $238.9791$. The proof refines
OpenAI's determinant proof that $G$ is irrational. That proof compares two bounds for a large determinant
whose entries are linear forms in $1$ and $G$. We use a new design of the construction and improve all three
ingredients of a measure. The denominators are bounded by one closed formula, valid for every design, which
we integrate in closed form. Nonvanishing at a rational number is proved for a size with no relation to
its denominator, by reduction modulo primes chosen with the Chebotarev density theorem. The determinant is bounded on a neighborhood of $G$
through a $4\times4$ Riemann--Hilbert problem and a four-sheeted algebraic curve. No global parametrix is
constructed. Uniqueness and bounds follow by compactness from local Airy and Bessel solutions and from a
vanishing lemma for the limit problem. The proof is formalized in the Lean proof assistant and
kernel-checked.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The result}
Catalan's constant
\[
 G=\sum_{j=0}^\infty\frac{(-1)^j}{(2j+1)^2}=L(2,\chi_{-4})=0.91596\,55941\,77219\ldots
\]
is the value at $s=2$ of the Dirichlet $L$-function of the nontrivial character modulo $4$. The
\emph{irrationality exponent} $\mu(\xi)$ of a real number $\xi$ is the infimum of the real numbers $\mu$
such that $|\xi-a/b|>b^{-\mu}$ for all integers $a$ and all sufficiently large integers $b$. Every
irrational number has $\mu(\xi)\ge2$, and almost every real number has $\mu(\xi)=2$. An
\emph{irrationality measure} is an explicit upper bound for $\mu(\xi)$.

\begin{theorem}\label{thm:main}
For all integers $a$ and all sufficiently large integers $b$,
\[
 \left|G-\frac ab\right|>b^{-238.9791}.
\]
In particular $\mu(G)\le238.9791$.
\end{theorem}

The theorem and every result it depends on are formalized in the Lean~4 proof assistant, and the proof is
kernel-checked. The formal proof has no unproved steps and uses only the standard axioms
(Section~\ref{sec:formal}). The use of AI in this work is disclosed at the end of the paper.

\subsection{Background}
Irrationality proofs for values of $L$-functions at integers usually follow Ap\'ery's proof for $\zeta(3)$
\cite{Apery79}. One constructs linear forms $q_n\xi-p_n$ with integer coefficients that tend to zero faster
than the coefficients grow. Beukers \cite{Beukers79} obtained Ap\'ery's forms as integrals of Legendre-type
polynomials. Hata \cite{Hata93} showed how much is gained by dividing the forms by the primes that divide all
their coefficients. Rhin and Viola \cite{RhinViola96,RhinViola01} found groups of transformations acting on
families of such integrals, and the resulting \emph{arithmetic method} gave the best measures for
$\zeta(2)$ and $\zeta(3)$ for many years. Marcovecchio \cite{Marcovecchio09} applied it to $\log2$, and
Zeilberger and Zudilin \cite{ZeilbergerZudilin20} to $\pi$, using integrals of Salikhov \cite{Salikhov08}.

For Catalan's constant the analogous linear forms exist but do not decay fast enough. Rivoal and Zudilin
\cite{RivoalZudilin2003} proved that one of the numbers $\beta(2),\beta(4),\ldots,\beta(2m)$ is irrational
for suitable $m$, where $\beta$ is the Dirichlet beta function. Fischler \cite{Fischler20} and Kumar and
Tosi \cite{KumarTosi26} obtained lower bounds for the number of irrational values in such families. These
results do not single out $G=\beta(2)$. Zudilin \cite{Zudilin2003} found an Ap\'ery-like recurrence for $G$
whose solutions tend to zero too slowly. Related constructions are described in
\cite{Zudilin02Cheb,Rivoal06,KrattRivoal08,KrattZudilin19,Zudilin19Survey}, and Nesterenko
\cite{Nesterenko16} compared their quality. Eskandari, Murty and Nemoto \cite{EMN2025} obtained linear forms
in $1$ and $G$ from a mixed motive, and Eskandari \cite{Eskandari2026} improved their exponent of
approximation. Calegari, Dimitrov and Tang proved the irrationality of $L(2,\chi_{-3})$ \cite{CDT2024} and
later gave the measure $24781$ for it \cite{CDT2025}.

\emph{Recent results.} Since September 2026 a series of new results in this area has appeared, several of
them obtained with AI systems. In October 2026 OpenAI proved that $G$ is irrational \cite{OpenAI2026}, and
that $\mu(\pi)=2$ \cite{OpenAIPi2026}, both with Lean formalizations. Liu, Jiang and Zhang proved
$\mu(\log r)=2$ for every rational $r>0$ with $r\ne1$ \cite{LiuJiangZhang26}. Fauzan proved that $\zeta(5)$
is irrational \cite{Fauzan2026}, and Giraudin deduced $\mu(\zeta(5))\le171$ \cite{Giraudin26z5}. Giraudin
also lowered the bounds for $\mu(\zeta(2))$ and $\mu(\zeta(3))$ \cite{Giraudin26,Giraudin26z3}. Lai proved
that $1$, $\zeta(3)$ and $\zeta(4)$ are linearly independent over $\Q$ \cite{Lai2026}.

\emph{Measures for $G$.} OpenAI's argument uses one large determinant whose entries are rational linear
combinations of $1$ and $G$. Jha \cite{Jha2026} turned it into the first measure, $\mu(G)\le10^8$. Carreira
\cite{Carreira2026} treated the five integer parameters of the construction as free and proved
$\mu(G)<2294$. In the third version of that paper he obtained $\mu(G)\le280.59$, with a computer-assisted
certificate. Bojnal \cite{Bojnal2026}, Xu \cite{Xu2026}, Davis \cite{Davis2026} and the MultiAgency agent
swarm \cite{MultiAgency2026} obtained intermediate bounds. The companion paper \cite{Litsey2026} lowered the
denominators through the corank of a matrix modulo $p$. It also raised OpenAI's energy bound for the decay,
and its proof is formalized in Lean. Building on that formalization, Petersen obtained the formally verified
bound $\mu(G)\le267.58$ \cite{Petersen26}. Kadlec \cite{Kadlec26} made the measure of \cite{Litsey2026}
effective, with an explicit range for $b$. A preprint of Sun \cite{Sun2026} claimed the irrationality of
$G$, but Wachs \cite{Wachs2026} showed that its main estimate is not justified.

\emph{Companion papers.} The paper \cite{Litsey2026b} proves measures for differences of trigamma values with
L\"owner determinants, and \cite{Litsey2026e} extends it to L\"owner determinants whose poles move with the
size of the matrix. The latter bounds its determinants through an equilibrium problem solved by a
two-sheeted algebraic curve. The present paper does the same for OpenAI's determinants. Here the analysis is
that of a Riemann--Hilbert problem, and the curve has four sheets.

\emph{Riemann--Hilbert problems.} Fokas, Its and Kitaev \cite{FIK92} characterized orthogonal polynomials by
a matrix Riemann--Hilbert problem. Deift and Zhou \cite{DeiftZhou93} introduced the nonlinear steepest
descent method for such problems. Deift, Kriecherbauer, McLaughlin, Venakides and Zhou \cite{DKMVZ99} used it
to obtain uniform asymptotics of orthogonal polynomials. Airy functions appear at the soft edges. The
book \cite{Deift00} is an introduction. Kuijlaars, McLaughlin, Van Assche and Vanlessen \cite{KMVV04} treated
weights on $[-1,1]$, with Bessel functions at the hard edges. We use the same local solutions.

\subsection{What a measure requires}\label{sec:intro-need}
Write $\Delta_N(X)=\det(\cA^0_N+X\cL_N)$, so that OpenAI's determinant is $\Delta_N(G)$, and let $Q_N$ be
the integer polynomial obtained by clearing denominators, as in \cite{Litsey2026}. Suppose $|G-a/b|$ is
small. Three properties of $Q_N$ turn OpenAI's comparison into a contradiction.
\begin{enumerate}[label=(\roman*)]
\item \emph{Denominators.} The coefficients of $\Delta_N$ have a common denominator of size
 $e^{(\Lambda+o(1))N^2}$, and $\deg Q_N\le dN$.
\item \emph{Smallness on a neighborhood.} $|\Delta_N(x)|\le e^{-(D+o(1))N^2}$ for every real $x$ with
 $|x-G|\le e^{-\rho N}$, not only at $x=G$.
\item \emph{Nonvanishing at the point.} $Q_N(a/b)\ne0$ for some $N$ of size about $\log b$.
\end{enumerate}
In the earlier determinant proofs for $G$ the size has to be a prime chosen according to $b$ (see idea~2
below). Here $N$ needs no relation to $b$. Each of the three properties is proved here by a different
argument from those of \cite{Litsey2026}.

\subsection{Outline of the proof}\label{sec:outline}
Suppose that $|G-a/b|<b^{-\mu}$ with $b$ large. Choose $N$ with $N\approx\mu\log b/\rho$ and
$Q_N(a/b)\ne0$, which (iii) allows. Then $|a/b-G|\le e^{-\rho N}$, so by (ii)
$|\Delta_N(a/b)|\le e^{-(D+o(1))N^2}$. By (i) the number $b^{dN}Q_N(a/b)$ is a nonzero integer. Hence
\[
 1\le\bigl|b^{dN}Q_N(a/b)\bigr|\le\exp\bigl(dN\log b-(\eta+o(1))N^2\bigr),\qquad \eta=D-\Lambda .
\]
The right side is less than $1$ as soon as $\mu>d\rho/\eta$. So $\mu(G)\le d\rho/\eta$
(Proposition~\ref{prop:criterion} gives the precise form). Since (iii) puts no condition on $N$ relative to
$b$, the argument needs no further conditions.

\subsection{New ideas}\label{sec:intro-ideas}
We use the design $(58,\frac{35}4,3,\frac{21}4,\frac{15}4)$ at sizes divisible by $4$. The three
ingredients are proved by three independent arguments.
\begin{enumerate}[label=\arabic*.,wide]
\item \emph{Denominators by one closed formula.} The corank modulo $p$ of the matrix of rational parts is
bounded below, at every prime of a range, by the maximum of an explicit finite family of lower bounds. The
family depends only on the relative order of the fractional parts of $b_0N/p$, $A_0N/p$, $L_0N/p$, $H_0N/p$,
$q_0N/p$ and $h_0N/p$. The bound holds for every design. Its density is a piecewise affine function of $N/p$,
periodic with period $4$ for our design. So the denominator exponent $\Lambda$ is an integral that we evaluate
in closed form. For our design it is a combination of rational numbers, logarithms and values of the digamma
function. The earlier bounds for $G$ either count corank savings on intervals of primes for one design
\cite{Litsey2026,Kadlec26,Petersen26}, or use a weighted sum over primes without corank savings
\cite{Carreira2026,Jha2026}. In \cite{Litsey2026}, for example, the corank was bounded on $113$ intervals of
primes. Here $\Lambda$ is the integral of one lower bound for the valuation, valid for every design, and the
integral is evaluated in closed form.
\item \emph{Nonvanishing without a condition on the denominator.} At the sizes $N=4p$ with $p$ prime, the
reduction modulo $p$ of the whole pencil $p^2\cA^0_N+Y\cL_N$ is a block matrix. Its determinant is a product
of powers of three fixed polynomials $F_0,F_1,F_{-1}$ in $Y$, of degree $211$, built from the matrices of
the integer design $(232,35,12,21,15)$ at size $1$. If no $F_\sigma$ has a root in $\F_p$ and their leading
coefficients are prime to $p$, then $\Delta_N(x)\ne0$ for every rational $x$. At the prime $1429$ the product
of the $F_\sigma$ is squarefree and has no root, which B\'ezout identities certify. By the Chebotarev density
theorem the primes with the same Frobenius class have positive density. So every interval
$(u_1\log b,u_2\log b]$ contains a size $N=4p$ with $\Delta_N(a/b)\ne0$. The earlier proofs certify three
fixed rational matrices modulo one prime, and then choose a prime size that does not divide $b$, or whose
square does not divide $b$. Here the polynomials $F_\sigma$ of degree $211$ are reduced modulo $1429$, and the
Chebotarev density theorem gives a prime size in each window, with no relation to $b$. As far as we know,
the Chebotarev density theorem has not been used before in this setting.
\item \emph{Smallness through a Riemann--Hilbert problem.} The determinant is the solvability condition of a
$4\times4$ Riemann--Hilbert problem. We bound it by four steps.
\begin{enumerate}[label=(\alph*)]
\item \emph{Auxiliary weights.} We multiply the weights of the positive half-line by a number $\alpha$ on
the unit circle, and the inner one of them by a further factor $\beta$. At $\alpha=1$, $\beta=-5$ the
determinant is OpenAI's. In each of $\alpha$, $\beta$ and the distance from $G$ it is a polynomial of degree
at most $n$. So it suffices to bound it for $\alpha$ on a fixed arc and $|\beta|\le e^{-\varsigma N}$, and
to extend the bound back. The cost is $e^{(n_0\varsigma+o(1))N^2}$, and $\varsigma>0$ is arbitrary. Small
$\beta$ removes a crossing point of the curve, and the free arc removes bad sizes. A polynomial without
zeros on a disc is at most $2^n$ times its center value there, so the neighborhood of $G$ costs nothing.
\item \emph{No global parametrix.} If the determinant is zero, the Riemann--Hilbert problem has a nonzero row
solution that vanishes at infinity. We take local solutions on finitely many open sets whose union is the
Riemann sphere: Airy functions at the simple branch points, elementary Bessel functions at the hard edge
$-1$, and the model jumps elsewhere. Montel's theorem gives uniqueness and bounds, provided the limit
problem has only the zero solution.
\item \emph{A vanishing lemma.} The limit problem has only the zero solution for all but finitely many
$\alpha$. The product of the four entries of a solution has jumps of modulus one, and the orders allowed
at the branch points and at infinity add up to zero. A subharmonic-maximum argument then forces $\alpha=1$.
\item \emph{An explicit curve.} The curve is the zero set of a quartic polynomial in $y$ with coefficients
rational in $\tau$. Two nodes and one period condition fix it. Its rate is given by nine regularized
integrals, and its height by the maximum of a harmonic function on one cubic path. Each needs one
polynomial approximation and one bound, on the whole path at once.
\end{enumerate}
The decay theorem holds for every design with a curve of the shape of Definition~\ref{def:curve}.
\end{enumerate}

\subsection{The constants}
Table~\ref{tab:constants} lists the constants of our design, per unit of $N$ or $N^2$.
\begin{table}[ht]\centering
\begin{tabular}{@{}llr@{}}\toprule
degree & $d$ & $211/4$\\
neighborhood exponent & $\rho$ & $265.483$\\
decay rate & $D$ & $6519.75127$\\
denominator exponent & $\Lambda$ & $<6461.151039$\\
difference & $\eta=D-\Lambda$ & $>58.600231$\\
\midrule
bound & $d\rho/\eta$ & $<238.9791$\\\bottomrule
\end{tabular}
\caption{The constants of the proof, as the formal proof uses them.}
\label{tab:constants}\end{table}
For comparison, \cite{Litsey2026} has $d=53$, $\rho=278.37$, $D=6447.47$, $\Lambda=6392.78$ and
$\eta=54.68$ for the design $(58,9,3,5,3)$. Both matrices have $58N$ rows.

\emph{Bounds, not values.} Both $D$ and $\Lambda$ are proved bounds: $D$ is a lower bound for the rate of
decay of $\Delta_N$, and $\Lambda$ an upper bound for the denominator exponent. Neither is proved to be
sharp. Numerically the rate of the curve is $6519.7512803\ldots$, and the formula of Section~\ref{sec:den}
gives $\Lambda=6461.1510383\ldots$ Sharpness is not used.

\begin{remark}\label{rem:stride32}
The method allows designs whose sizes are multiples of larger integers. For the design
$(58,\frac{35}4,\frac{101}{32},\frac{169}{32},\frac{123}{32})$ at sizes divisible by $32$, a paper proof
gives $\mu(G)\le238.5225$. Its curve has the shape of Definition~\ref{def:curve}, and its rate and height
are bounded by directed interval computations. Its decay bound uses an earlier form of the analysis, not
Theorem~\ref{thm:solves}. The proof was checked independently. It is not part of the formal proof, and we do
not state it as a theorem. The obstacle to formalizing it is the size of the nonvanishing computation. At the
prime $2543$ it needs three polynomials of degree $1687$ over $\F_{2543}$, obtained from characteristic
polynomials of matrices of order $1687$. Projected from a measured small case, each takes $62$ to $69$
thousand seconds of kernel time, against about $1.9$ thousand seconds for all three polynomials of degree
$211$ used here.
\end{remark}

\subsection{Organization}
Section~\ref{sec:construction} recalls the construction and proves the criterion that turns (i)--(iii) into
a measure. Section~\ref{sec:den} bounds the denominators. Section~\ref{sec:nv} proves nonvanishing.
Sections~\ref{sec:rh}--\ref{sec:g239} prove smallness on a neighborhood:
Section~\ref{sec:rh} writes the determinant as a Riemann--Hilbert problem, Section~\ref{sec:hard} reduces
the bound to easy weights, Section~\ref{sec:solve} solves the problem with a curve, and
Section~\ref{sec:g239} constructs the curve of our design. Section~\ref{sec:formal} describes the
formalization.

\subsection{Notation}
We use the notation of \cite{Litsey2026} and of OpenAI's paper \cite{OpenAI2026} for the construction. We
write $\log$ for the natural logarithm and $v_p$ for the $p$-adic valuation. For $\tau\in\C\setminus\R$ we
write $\sq=(\tau-1)^{1/2}(\tau+1)^{1/2}$ with principal branches, $z_1(\tau)=\tau-\sq$ and
$z_2(\tau)=\tau+\sq$. These are the two preimages of $\tau$ under the Joukowski map
$z\mapsto\frac12(z+z^{-1})$. Matrix entries and sheets are numbered from $1$ to $4$, and $E_{ij}$ is the
matrix unit.

\section{The construction and the criterion}\label{sec:construction}

\subsection{Designs}
Following Carreira \cite{Carreira2026} and \cite{Litsey2026} we call a quintuple
$(n_0,b_0,q_0,g_0,h_0)$ of rational numbers with $n_0,b_0,q_0,h_0>0$, $g_0\ge0$ and $2g_0<n_0$ a
\emph{design}. For each size $N\ge1$ at which $n_0N,\dots,h_0N$ are integers we write
\begin{gather*}
 n=n_0N,\quad b=b_0N,\quad q=q_0N,\quad g=g_0N,\quad h=h_0N,\\
 L=n+b+q,\quad C=L+g,\quad H=C+h,\quad A=b+q+2g ,
\end{gather*}
and $L_0=L/N$, $C_0=C/N$, $H_0=H/N$, $A_0=A/N$. In \cite{Litsey2026} the five numbers are integers and
every $N$ is allowed. We work throughout with the design $(58,\frac{35}4,3,\frac{21}4,\frac{15}4)$ at the
sizes $N$ divisible by $4$, for which
\[
 n=58N,\quad L=\tfrac{279}4N,\quad C=75N,\quad H=\tfrac{315}4N,\quad A=\tfrac{89}4N .
\]
Its matrix at size $N=4m$ is the matrix at size $m$ of the integer design
$(232,35,12,21,15)$.
Sections~\ref{sec:nv}--\ref{sec:g239} use this integer design where integer exponents are needed.

OpenAI's determinant $\Delta_N(G)$ is that of the $n\times n$ matrix $\cA_N=\cA^0_N+G\cL_N$ of
\cite[\S2]{Litsey2026}, whose entries are double integrals against the Cauchy kernel. Put
$\Delta_N(X)=\det(\cA^0_N+X\cL_N)\in\Q[X]$. Its degree is at most $n-g=\frac{211}4N$
\cite[Lemma~2.1]{Litsey2026}. So $d=\frac{211}4$.

\subsection{The criterion}\label{ssec:criterion}
The following criterion turns the three properties of \S\ref{sec:intro-need} into a measure.

\begin{proposition}\label{prop:criterion}
Let $Q_N=\cD'_N\Delta_N\in\Z[X]$ with $\deg Q_N\le dN$ and $\log\cD'_N\le(\Lambda+o(1))N^2$. Suppose that
$|\Delta_N(x)|\le e^{-(D-\varepsilon)N^2}$ for every real $x$ with $|x-G|\le e^{-(\rho+\varepsilon)N}$, for
every $\varepsilon>0$ and all large $N$. Suppose also that $\eta=D-\Lambda>0$ and that (iii) holds in the
form of Theorem~\ref{thm:nv}. Then $|G-a/b|>b^{-\mu}$ for every $\mu>d\rho/\eta$ and all large $b$.
\end{proposition}

\begin{proof}
Choose $u_1<u_2$ with $d/\eta<u_1$ and $\rho u_2<\mu$. This is possible because $\rho d/\eta<\mu$. Fix
$\varepsilon>0$ so small that $d/u_1<\eta-3\varepsilon$ and $(\rho+\varepsilon)u_2<\mu$. Suppose
$|G-a/b|\le b^{-\mu}$ with $b$ large. By Theorem~\ref{thm:nv} there is an $N\in[u_1\log b,u_2\log b]$ with
$\Delta_N(a/b)\ne0$. Then $|a/b-G|\le b^{-\mu}\le e^{-(\rho+\varepsilon)N}$, so
$|\Delta_N(a/b)|\le e^{-(D-\varepsilon)N^2}$. The number $b^{dN}Q_N(a/b)$ is a nonzero integer. Hence
\[
 0\le dN\log b+(\Lambda+\varepsilon)N^2-(D-\varepsilon)N^2\le N^2\Bigl(\frac d{u_1}-\eta+2\varepsilon\Bigr)<0,
\]
a contradiction.
\end{proof}

The formal proof of Proposition~\ref{prop:criterion}, \lean{beta_design_measure}, holds for every design of
the construction and includes the bound for the denominators. Theorem~\ref{thm:main} follows from it, from
Theorems~\ref{thm:den}, \ref{thm:nv} and \ref{thm:decay}, and from
\[
 \frac{d\rho}{\eta}<\frac{211}4\cdot\frac{265.483}{58.600231}<238.9791 .
\]

\section{Denominators}\label{sec:den}

This section bounds the common denominator of the coefficients of $\Delta_N$. The method is that of
\cite[\S\S3--4]{Litsey2026}: a lower bound for the corank modulo $p$ of the matrix of rational parts gives a
lower bound for the $p$-adic valuation, prime by prime, and the weighted prime number theorem sums the
logarithms. What is new is the form of the corank bound. It is one formula for all designs, and its integral
is evaluated in closed form.

\subsection{Corank and valuation}
For an odd prime $p$ with $H<p^2$ let $\nu_N(p)$ be the corank modulo $p$ of $p^2\cA^0_N$, as in
\cite[\S3]{Litsey2026}. Then
\[
 v_p\bigl(\Delta_N(z)\bigr)\ge\nu_N(p)-2n
\]
for every rational $z$ with denominator prime to $p$ \cite[Prop.~3.3]{Litsey2026}. For the odd primes
$\sqrt H<p\le H$ OpenAI's count of poles gives $v_p(\Delta_N(z))\ge-\ell_N(p)$ \cite[\S3]{OpenAI2026}, with
the explicit pole count $\ell_N(p)$ of \cite[\S3]{Litsey2026}. That formula holds for all designs. For our
design $\ell_N(p)=Nf(p/N)$ up to integer rounding, with a piecewise linear function $f$ of $\theta=p/N$, and
$f(\theta)=2n_0=116$ for $\theta\le\frac{119}4$. The prime $2$ contributes $\Lambda_2\log2$ per unit of
$N^2$, with
\[
 \Lambda_2=\frac{(n_0+H_0-b_0)^2}8-\frac{n_0^2}2=366
\]
by the identity of \cite[(3.3)]{Litsey2026}. The primes $p\le\sqrt H$ contribute $o(N^2)$ in total.

\subsection{The corank bound}\label{ssec:gain}
Put $\theta_G=\min\bigl(n_0,\frac12(n_0+q_0-g_0+h_0)\bigr)$. For our design $\theta_G=\frac{119}4$. In the
range $p\le\theta_GN$ the pole count is $2n$, so every unit of corank lowers the exponent.

At a prime $p$ in this range put $y=N/p$, and consider the fractional parts
\begin{gather*}
 \mathsf t_0=\{b_0y\},\quad \mathsf t_1=\{A_0y\},\quad \mathsf t_2=\{L_0y\},\quad \mathsf t_3=\{H_0y\},\\
 \mathsf t_4=\{q_0y\},\quad \mathsf t_5=\{h_0y\},\quad \mathsf t_6=\{h_0y+\tfrac12\}.
\end{gather*}
The \emph{type} of $p$ is the relative order of $\mathsf t_0,\dots,\mathsf t_3$, together with the relative
order of $\mathsf t_4$, $1-\mathsf t_6$ and $1-\mathsf t_5$. It records how the blocks of rows and columns of
$\cA^0_N$ fall into the residue classes modulo $p$.

\begin{theorem}\label{thm:gain}
Let $N\ge1$ be a size of the design, and let $p\ge5$ be a prime with $H\le p^2-p$. There is an integer
$\nu^*_N(p)\le\nu_N(p)$, the largest of an explicit finite family of lower bounds for the corank determined by
the type of $p$, such that the minimum of $v_p$ over the coefficients of $\Delta_N$ is at least
\[
 \begin{cases}
 0,&p>H,\\
 \max\bigl(-\ell_N(p),\,-2n+\nu^*_N(p)\bigr),&p\le\theta_GN,\\
 -\ell_N(p),&\text{otherwise}.
 \end{cases}
\]
This holds for every design.
\end{theorem}

Each member of the family is an integer combination of the sizes of the residue blocks of rows and columns.
It is proved to be a lower bound for the corank by the counting inequality of \cite[Thm.~4.1]{Litsey2026},
applied to constant subspaces as in \cite[Thm.~A.1]{Litsey2026}. The members come from the full set of rows,
from unions of residue blocks of rows, and from comb-shaped selections of rows. The family is indexed by fixed
finite sets and by comparisons between its coefficients. There is no search. The only hypotheses are
primality, the range of $p$ and the guard $2g_0<n_0$. In the formal proof the law is \lean{betaLaw}, and each
member is proved to be a lower bound for the corank (\lean{betaLawGain_le_corank}).

Let $\mathsf g_0,\dots,\mathsf g_4$ be the gaps between consecutive terms of
$0\le\mathsf t_{\pi_0}\le\dots\le\mathsf t_{\pi_3}\le1$, where $\pi$ is the order of the type. At the level of
densities each member becomes an affine function
\[
 c+\sum_{i=0}^4w_i\mathsf g_i+v_0\mathsf t_4+v_1(1-\mathsf t_6)+v_2(1-\mathsf t_5)+\tfrac12v_3
\]
with integer coefficients depending only on the type. Let $\mathsf V(y)$ be the largest of them and $0$. The
corank profile is then
\[
 \kappa(\theta)=\theta\,\mathsf V(1/\theta)\qquad(0<\theta\le\theta_G),
\]
and $\kappa=0$ for $\theta>\theta_G$. Since $4b_0,\dots,4h_0$ are integers, $\mathsf V$ is periodic with
period $4$ and piecewise affine.

\subsection{The closed form}
By the weighted prime number theorem \cite[\S3]{Litsey2026}, the bounds above give integers $\cD_N$ with
$\cD_N\Delta_N(i)\in\Z$ for every integer $i$ and $\log\cD_N\le(\Lambda+o(1))N^2$, where
\begin{equation}\label{eq:Lambda}
 \Lambda=\Lambda_2\log2+\int_0^{H_0}f(\theta)\,d\theta-\int_0^{\theta_G}\kappa(\theta)\,d\theta .
\end{equation}
As in \cite[(3.5)]{Litsey2026}, $Q_N=(dN)!\,\cD_N\Delta_N$ then has integer coefficients and degree at most
$dN$.

The last integral is computed as follows. With $y=1/\theta$ it equals
$\int_{1/\theta_G}^\infty\mathsf V(y)y^{-3}\,dy$. Let $P=4$ be the period. On a piece $[u,v]$ of one period
on which $\mathsf V(y)=\mathsf V(u)+\lambda(y-u)$, summing the translates by $Pk$, $k=0,1,2,\dots$, gives
\begin{multline*}
 \sum_{k\ge0}\int_{u+Pk}^{v+Pk}\mathsf V(y)\,y^{-3}\,dy\\
 =\frac{\mathsf V(u)\psi'(u/P)-\mathsf V(v)\psi'(v/P)}{2P^2}+\frac{\lambda}{2P}\bigl(\psi(v/P)-\psi(u/P)\bigr),
\end{multline*}
where $\psi$ is the digamma function and $\mathsf V(v)$ means the limit from the left. Indeed each translate is
computed by integration by parts, and $\sum_k(u+Pk)^{-2}=P^{-2}\psi'(u/P)$ and
$\sum_k\bigl(1/(u+Pk)-1/(v+Pk)\bigr)=P^{-1}\bigl(\psi(v/P)-\psi(u/P)\bigr)$. For our design the trigamma
terms cancel: the closed form computed in the formal proof contains no trigamma values. So for our design
$\Lambda$ is a finite combination of rational numbers, logarithms and values of the digamma function at
rational points. For other designs trigamma values can occur.

\begin{theorem}\label{thm:den}
For the design $(58,\frac{35}4,3,\frac{21}4,\frac{15}4)$, $\Lambda<6461.151039$.
\end{theorem}

The formal proof evaluates the content of the construction in closed form, as an expression with $1187$
values of the digamma function, and bounds it from below by interval arithmetic (\lean{g239_value},
\lean{g239_hv}). It does not use the decomposition \eqref{eq:Lambda} in this form. Numerically
\begin{gather*}
 \int_0^{H_0}f=\frac{199367}{32},\qquad\int_0^{119/4}\kappa=22.7595797\ldots,\\
 \Lambda=366\log2+\frac{199367}{32}-22.7595797\ldots=6461.1510383\ldots
\end{gather*}
These decimal values are not part of the formal proof.

\section{Nonvanishing}\label{sec:nv}

This section proves property (iii) with a size that has no relation to the denominator of the rational
number. The proof extends OpenAI's reduction modulo $p$ at prime sizes from the point $X=G$ to the whole
pencil, and chooses the prime with the Chebotarev density theorem.

In this section $(n_0,b_0,q_0,g_0,h_0)=(232,35,12,21,15)$ is the integer design, and $H_0=315$. Its matrix
at size $p$ is our matrix at size $N=4p$, with $n=232p$ rows.

\subsection{The pencil modulo $p$}
Let $B$ be the rational $(n_0+1)\times n_0$ matrix of the entries of $\cA^0_4$, the rational part of the
integer design at size $1$, for the rows $0,\dots,n_0$, and let $B'$ be the matrix of the entries of $\cL_4$
for the same rows. As in \cite[\S3]{Litsey2026} let $B_\sigma$ have rows $B_r+\sigma B_{r+1}$, $0\le r<n_0$,
and let $B'_\sigma$ have rows $B'_r+\sigma B'_{r+1}$. Put
\[
 F_\sigma(Y)=\det\bigl(B_\sigma+YB'_\sigma\bigr)\in\Q[Y],\qquad\sigma\in\{0,1,-1\}.
\]
For our design each $F_\sigma$ has degree $n_0-g_0=211$.

\begin{proposition}\label{prop:pencil}
Let $p>H_0$ be an odd prime, and let $\bar F_\sigma(Y)=\det(\bar B_\sigma+Y\bar B'_\sigma)\in\F_p[Y]$, where
the bar denotes reduction modulo $p$ of $p$-integral entries. Ordering rows and columns by residue blocks, the
reduction modulo $p$ of $p^2\cA^0_{4p}+Y\cL_{4p}$ has determinant
\[
 c_p\;\bar F_0(\epsilon Y)\,\bar F_1(\epsilon Y)^{(p-1)/2}\,\bar F_{-1}(\epsilon Y)^{(p-1)/2},
 \qquad\epsilon=(-1)^{(p-1)/2},
\]
with a nonzero constant $c_p\in\F_p$.
\end{proposition}

\begin{proof}
Write the row index as $r=pr_0+i$ with $0\le r_0<n_0$ and $0\le i<p$. As in the proof of
\cite[\S3]{Litsey2026}, the relation $(1-t)^p\equiv1-t^p$ expresses the reduced rows through those at size
$1$ and the successor row $r_0+1$. The same holds for the coefficient of $G$, whose entries are built from the
central binomial coefficients $c_l$ of \cite[(2.3)]{Litsey2026}. So the reduction is
$a^{\mathsf T}\otimes X_0+(aT)^{\mathsf T}\otimes X_1$, where $X_0$ and $X_1$ are the pencils of the rows $r_0$
and $r_0+1$ at size $1$. Here $a$ is a fixed invertible $p\times p$ matrix and $T$ is the reversal of the
residues. The sign $\epsilon$ is absorbed in the variable. The reversal has the eigenvalue $0$ once and $\pm1$
each $(p-1)/2$ times. Diagonalizing it gives $\det X_0\det(X_0+X_1)^{(p-1)/2}\det(X_0-X_1)^{(p-1)/2}$, up to
$(\det a)^{n_0}$.
\end{proof}

At $Y=0$ this is the identity of \cite[\S3]{Litsey2026}. Proposition~\ref{prop:pencil} is
\lean{det_pencilRes}, with the block structure \lean{pencilRes_eq_blockPencil} and the determinant of a block
pencil \lean{det_blockPencil}.

\subsection{Two charts}
Let $x$ be rational. Then $\Delta_{4p}(x)=p^{-2n}\det(p^2\cA^0_{4p}+Y\cL_{4p})$ at $Y=p^2x$. Let $P(Y)$ be
this determinant, a polynomial with $p$-adic integer coefficients. Its degree is at most $(n_0-g_0)p$, and the
coefficient of that degree reduces to $c_p$ times the product of the leading coefficients of the
$\bar F_\sigma$, up to $\epsilon$.

\begin{lemma}\label{lem:charts}
Let $p$ be large, and suppose that no $\bar F_\sigma$ has a root in $\F_p$ and that the leading coefficients
of the $\bar F_\sigma$ are nonzero. Then $\Delta_{4p}(x)\ne0$ for every rational $x$.
\end{lemma}

\begin{proof}
If $Y=p^2x$ is a $p$-adic integer, reduce $P(Y)$ modulo $p$. By Proposition~\ref{prop:pencil} the residue is
$c_p$ times a product of values of the $\bar F_\sigma$, which are nonzero. So $P(Y)\ne0$. If $Y$ is not a
$p$-adic integer, the leading coefficient of $P$ is a $p$-adic unit, and the leading term dominates every
other term in $p$-adic absolute value. So again $P(Y)\ne0$.
\end{proof}

This is the dichotomy of \lean{charts_of_integral_pencil}. The first case is the integral chart, and the
second the reciprocal chart.

\subsection{Primes without roots}
Let $g_\sigma$ be a monic integer polynomial whose roots are those of $F_\sigma$ multiplied by a fixed
nonzero integer, and let $K$ be the splitting field of $g_0g_1g_{-1}$. For a prime $p$ at which the reduction
of $g_0g_1g_{-1}$ is squarefree, the roots of the reduction in $\F_p$ correspond to the roots fixed by a
Frobenius element at $p$ (\lean{rootFree_iff_frobenius_fixedPointFree}). So the reduction has no root in
$\F_p$ exactly when Frobenius acts on the roots without fixed points.

\begin{lemma}\label{lem:chebotarev}
Let $\mathsf C$ be a conjugacy class of $\mathrm{Gal}(K/\Q)$. Every interval $(u_1X,u_2X]$ with
$0<u_1<u_2$ contains, for all large $X$, a prime unramified in $K$ whose Frobenius class is $\mathsf C$.
\end{lemma}

This follows from the Chebotarev density theorem, since such primes have density $|\mathsf C|/[K:\Q]>0$. It
is \lean{frobenius_primes_in_relative_window}, which uses the Chebotarev density theorem of the Tau Ceti
library \cite{TauCeti}.

\subsection{The witness at $1429$}
For our design the leading coefficients of the $F_\sigma$ are prime to $1429$, and the reduction of
$g_0g_1g_{-1}$ modulo $1429$ is a product of three polynomials of degree $211$ in $\F_{1429}[Y]$. Two
B\'ezout identities certify its properties:
\[
 U_1\Pi+V_1\Pi'=1,\qquad U_2\Pi+V_2\,(Y^{1429}-Y)=1\qquad\text{in }\F_{1429}[Y],
\]
for explicit polynomials $U_1,V_1,U_2,V_2$, where $\Pi$ is the reduced product. The first says that $\Pi$ is
squarefree, so $1429$ is unramified in $K$. The second says that $\Pi$ has no root in $\F_{1429}$, so the
Frobenius class $\mathsf C$ at $1429$ fixes no root.

\begin{theorem}\label{thm:nv}
Let $0<u_1<u_2$ and $\mu>0$. For all large $b$ and every integer $a$ with $|G-a/b|\le b^{-\mu}$ there is an
$N$ divisible by $4$ with $u_1\log b\le N\le u_2\log b$ and $\Delta_N(a/b)\ne0$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:chebotarev} the interval $[\frac{u_1}4\log b,\frac{u_2}4\log b]$ contains, for $b$ large, a
prime $p$ with Frobenius class $\mathsf C$, outside any fixed finite set. We exclude the primes at which the
reduction of $g_0g_1g_{-1}$ is not squarefree, those dividing the scaling integer, a leading coefficient or a
denominator of an entry of $B$ or $B'$, and $p\le H_0$. At the remaining primes $\bar F_\sigma$ is the
reduction of $F_\sigma$. Frobenius at $p$ fixes no root, so no $\bar F_\sigma$ has a root in $\F_p$.
Lemma~\ref{lem:charts} gives $\Delta_{4p}(a/b)\ne0$. Take $N=4p$.
\end{proof}

The proof gives $N=4p$ with $p$ prime and does not use the closeness of $a/b$ to $G$. The formal statement,
\lean{g239_nvWindow_final}, has the form above, which is what Proposition~\ref{prop:criterion} needs.

\section{The determinant as a Riemann--Hilbert problem}\label{sec:rh}

The remaining sections prove property (ii). In Sections~\ref{sec:rh}--\ref{sec:solve} the design is an
integer design and $N$ is any size. Section~\ref{sec:g239} returns to our design. This section writes the determinant, with two auxiliary weights,
as the solvability condition of a Riemann--Hilbert problem, in the manner of Fokas, Its and Kitaev
\cite{FIK92}.

\subsection{Auxiliary weights}
For real $x\ne0$ put $t=2x/(1+x^2)\in[-1,1]$. Then $1/t$ is the image of $x$ under the Joukowski map, and $x$
and $1/x$ give the same $t$. For complex $\alpha,\beta$ define the weight
\[
 w_{\alpha,\beta}(x)=\begin{cases}\frac12,&x<0,\\-\frac{\alpha\beta}4,&0<x<1,\\-\frac\alpha4,&x>1.\end{cases}
\]
We use six exponents $\mathbf e=(n,b,q,g,h,C)$ with $C$ independent, because the steps of
Section~\ref{sec:hard} change them one at a time. We call $\mathbf e$ \emph{admissible} if $n\ge1$, $0\le g$,
$2g<n$, $b,q,h\ge1$ and $n+g+1\le C$. For $0\le r,k<n$ let
\begin{equation}\label{eq:entry}
 \begin{split}
 a_{rk}(\alpha,\beta)=\int_\R w_{\alpha,\beta}(x)\,x^{r-g}&(1-t)^ht^{C-1}\frac{4|x|}{(1+x^2)^2}\\
 &\times\int_0^1\frac{s^{b+k}(1-s)^q}{1-ts}\,ds\,dx ,
 \end{split}
\end{equation}
with $t=t(x)$, and $\Det(\mathbf e;\alpha,\beta)=\det(a_{rk}(\alpha,\beta))$. The weights $-\alpha\beta/4$
and $-\alpha/4$ belong to the inner and outer preimages of one point.

\begin{proposition}\label{prop:catalan-E}
Let $\mathbf e_N$ be the exponents of the design at size $N$, let $a_{rk}$ be the entries \eqref{eq:entry} at
$\mathbf e_N$, and let
\[
 E_N(\alpha,\beta,\varpi)=\det\bigl(a_{rk}(\alpha,\beta)+\varpi\,\cL_N(r,k)\bigr).
\]
Then $\Delta_N(G+\varpi)=E_N(1,-5,\varpi)$ for every complex $\varpi$. Moreover $E_N$ is a polynomial in
$(\alpha,\beta,\varpi)$ of degree at most $n$ in each variable.
\end{proposition}

The first statement splits the Chebyshev polynomials of \cite{OpenAI2026} into powers of $x$ and changes
variables by $x\mapsto1/x$ in one term. At $\alpha=1$, $\beta=-5$ the weights on the two halves of the
positive axis are $\frac54$ and $-\frac14$. The second statement holds because each entry is affine in
$\alpha$, in $\beta$ and in $\varpi$. Proposition~\ref{prop:catalan-E} is \lean{Beta.eval_deltaPoly_eq} and
\lean{Beta.E_poly}.

\subsection{The problem}
Put $\Omega(\tau)=2\pi i\,(1-1/\tau)^h\tau^{-C}/\sq$. For real $x\notin\{-1,0,1\}$ define the jump matrix
$J(x;\tau)$, for $\tau$ near $x$, by
\begin{align*}
 J&=I+\Omega\bigl(w_2z_2^{-g}E_{13}+w_1z_1^{-g}E_{23}\bigr) &&x<-1\text{ with }w_1=w_2=-\tfrac12,\\
 &&&x>1\text{ with }w_1=-\tfrac{\alpha\beta}4,\ w_2=-\tfrac\alpha4,\\
 J&=\Pi_{12} &&-1<x<0,\\
 J&=\Pi_{12}+\tau^b(1-\tau)^qE_{34} &&0<x<1,
\end{align*}
where $\Pi_{12}$ is the permutation matrix that exchanges the first two coordinates.

\begin{definition}\label{def:rh}
Let $v_\infty\in\C^4$. A \emph{row solution with value $v_\infty$ at infinity} is a holomorphic row vector
$v$ on $\C\setminus\R$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item Near each real $x\notin\{-1,0,1\}$, $v$ from above and $vJ(x;\cdot)$ from below are restrictions of
one analytic function. That is, $v_+=v_-J$.
\item $v$ is bounded near $0$ and near $1$. Near $-1$ its first, second and fourth entries are bounded, and
its third entry is $O(|\tau+1|^{-1/2})$.
\item $v(\tau)\operatorname{diag}(\tau^{-n},\tau^{-1},1,\tau^n)\to v_\infty$ as $\tau\to\infty$.
\end{enumerate}
A \emph{matrix solution} is a $4\times4$ matrix $Y$ whose $r$-th row is a row solution with value $e_r$.
\end{definition}

The first two entries of a solution are values of one Laurent polynomial at $z_2(\tau)$ and $z_1(\tau)$, the
third is its Cauchy transform against the row weights, and the fourth its Cauchy transform against the
column weights.

\begin{proposition}\label{prop:rh}
Let $\mathbf e$ be admissible. If $\Det(\mathbf e;\alpha,\beta)=0$, there is a nonzero row solution with value
$0$ at infinity. If $\Det(\mathbf e;\alpha,\beta)\ne0$, there is a matrix solution.
\end{proposition}

A vector in the kernel of the matrix gives a Laurent polynomial whose moments against all columns vanish,
and its Cauchy transforms then decay one order faster. The second part is linear algebra. These are
\lean{Beta.exists_row} and \lean{Beta.exists_sol}.

\subsection{Single steps}\label{ssec:steps}
Six single changes of the exponents occur:
\begin{gather*}
 n^+:\ n\mapsto n+1,\qquad (ng)^+:\ (n,g)\mapsto(n+1,g+1),\qquad b^-:\ b\mapsto b-1,\\
 q^+:\ q\mapsto q+1,\qquad (bC)^+:\ (b,C)\mapsto(b+1,C+1),\\
 h^+:\ (q,C,h)\mapsto(q-1,C-1,h+1).
\end{gather*}

\begin{proposition}\label{prop:steps}
Let $\mathbf e$ and its image $\mathbf e'$ under a step $m$ be admissible, $\Det(\mathbf e;\alpha,\beta)\ne0$
and $Y$ a matrix solution for $\mathbf e$. Then
$|\Det(\mathbf e';\alpha,\beta)|=c_m|v_m||\Det(\mathbf e;\alpha,\beta)|$, where, with limits at $0$ and $1$
taken off the real line,
\[
\begin{array}{@{}lll@{}}\toprule
\text{step }m&c_m&v_m\\\midrule
n^+&2\pi\,2^n&\lim_{\tau\to\infty}\tau^{n+1}Y_{14}(\tau)\\
(ng)^+&4\pi&\lim_{\tau\to\infty}\tau^{n+1}Y_{24}(\tau)\\
b^-&1&\lim_{\tau\to0}Y_{44}(\tau)\\
q^+&1&\lim_{\tau\to1}(Y^{-1})_{44}(\tau)\\
(bC)^+&1&\lim_{\tau\to0}Y_{33}(\tau)\\
h^+&1&\lim_{\tau\to1}(Y^{-1})_{33}(\tau)\\\bottomrule
\end{array}
\]
\end{proposition}

The first two steps add a row and a column, and the others change the column density or the Cauchy kernel by
a rank-one term. None uses the values of the weights. This is \lean{Beta.step_eq}.

\subsection{The disc}\label{ssec:disc-lemma}
Let $\mathsf s(\xi)=(1-\xi)^{h+q}\xi^{-(C-b+h)}(1-\xi^2)^{-1/2}$ and, when $\Det(\mathbf e;\alpha,\beta)\ne0$,
\[
 \cK(\xi,\xi')=\sum_{0\le k,r<n}\xi^k\bigl(A^{-1}\bigr)_{kr}T_{r-g}(\xi'),
\]
where $A=(a_{rk}(\alpha,\beta))$ and $T_{-m}=T_m$. The matrix solution gives
\begin{equation}\label{eq:kernel}
 (\xi'-\xi)\cK(\xi,\xi')=\frac1{4\pi i}\sum_{i=1}^4\bigl(Y(\xi)^{-1}\bigr)_{4i}
 \Bigl(z_2(\xi')^{-g}Y_{i1}(\xi')+z_1(\xi')^{-g}Y_{i2}(\xi')\Bigr)
\end{equation}
for $\xi,\xi'\notin\R$ (\lean{Beta.kernel_eq}). The coefficient of $G$ has a representation by residues on a
loop around $0$. So $E_N(\alpha,\beta,\varpi)$ is $\Det(\mathbf e_N;\alpha,\beta)$ times the determinant of
the identity plus $\varpi$ times an integral operator on the loop with kernel $\cK\mathsf s$. A contraction
in the supremum norm excludes zeros. We do not reproduce the proof.

\begin{lemma}\label{lem:disc}
Let $\Det(\mathbf e_N;\alpha,\beta)\ne0$. Let $\mathbf c\colon[0,1]\to\C$ be Lipschitz with constant
$\mathrm{Lip}(\mathbf c)$, with $\mathbf c(0)\in(0,1)$, $\mathbf c(1)\in(-1,0)$ and $\Im\mathbf c(s)>0$ for $0<s<1$.
Let $\mathcal C$ be the loop formed by $\mathbf c$ and its reflection. Suppose that
$|\cK(\xi,\xi')|\le\Xi_1(\xi)\Xi_2(\xi')$ on $\mathcal C\times\mathcal C$, with $\Xi_2>0$ continuous, and
that $2\,\mathrm{Lip}(\mathbf c)|\varpi|\,\Xi_1(\xi)\Xi_2(\xi)|\mathsf s(\xi)|\le r_0$ on $\mathcal C$ for some
$r_0<1$. Then $E_N(\alpha,\beta,\varpi)\ne0$.
\end{lemma}

This is \lean{Beta.disc}.

\section{Bounds at small weights give smallness}\label{sec:hard}

This section proves the bound on the neighborhood from bounds for single steps, at weights where the problem
is easy. The statement is abstract and uses only that the determinants are polynomials of bounded degree.

\begin{theorem}\label{thm:hard}
Let $W,n_0\ge1$, let $\Gamma_0,\dots,\Gamma_{W-1}$ and $\rho$ be real, and for $j\ge1$ let
$\Det_{j,i}(\alpha,\beta)$, $0\le i\le W$, and $E_j(\alpha,\beta,\varpi)$ be complex-valued functions.
Suppose that
\begin{enumerate}[label=(\alph*)]
\item $\Det_{j,W}=\Det_{j+1,0}$ and $E_j(\alpha,\beta,0)=\Det_{j,0}(\alpha,\beta)$,
\item $E_j$ is a polynomial of degree at most $n_0j$ in each of $\alpha$, $\beta$ and $\varpi$,
\item for every $\varsigma>0$ there is a closed arc $\mathcal A$ of positive length on the unit circle such
that, for every $\varepsilon>0$, all large $j$, all $\alpha\in\mathcal A$ and all $|\beta|\le e^{-\varsigma
j}$: $\Det_{j,i}\ne0$ and $|\Det_{j,i+1}|\le e^{(\Gamma_i+\varepsilon)j}|\Det_{j,i}|$ for $i<W$, and
$E_j(\alpha,\beta,\varpi)\ne0$ for $|\varpi|\le e^{-\rho j}$.
\end{enumerate}
Then for all $\alpha_0,\beta_0\in\C$ and $\varepsilon>0$, and all large $j$,
\[
 |E_j(\alpha_0,\beta_0,\varpi)|\le\exp\Bigl(\Bigl(\frac12\sum_{i<W}\Gamma_i+\varepsilon\Bigr)j^2\Bigr)
 \qquad(|\varpi|\le e^{-\rho j}).
\]
\end{theorem}

\begin{proof}
Let $\Sigma=\sum_i\Gamma_i$. Fix $\varsigma$, the arc $\mathcal A$ and $\varepsilon$, and let $j_1$ be such
that (c) holds for $j\ge j_1$. Let $J>j_1$, $\alpha\in\mathcal A$ and $|\beta|\le e^{-\varsigma J}$. Then
$|\beta|\le e^{-\varsigma j}$ for $j_1\le j\le J$, so (c) applies at all these levels with the same $\beta$.
Multiplying the steps and using (a),
\[
 \log|\Det_{J,0}|\le\log|\Det_{j_1,0}|+\sum_{j_1\le j<J}(\Sigma+W\varepsilon)j
 \le\Bigl(\frac\Sigma2+\frac{W\varepsilon}2\Bigr)J^2+O(J),
\]
since $\Det_{j_1,0}=E_{j_1}(\cdot,\cdot,0)$ is a polynomial, bounded for $|\alpha|=1$, $|\beta|\le1$.

\emph{The neighborhood.} By (c) the polynomial $\varpi\mapsto E_J(\alpha,\beta,\varpi)$ has no zero in
$|\varpi|\le R=e^{-\rho J}$. Writing it as $c\prod_i(\varpi-r_i)$ with $|r_i|>R$ and at most $n_0J$ factors
gives $|E_J(\alpha,\beta,\varpi)|\le2^{n_0J}|\Det_{J,0}(\alpha,\beta)|$ for $|\varpi|\le R$.

\emph{The weight $\beta$.} Let $P(\beta)=E_J(\alpha,\beta,\varpi)$, of degree at most $m=n_0J$, and
$r=e^{-\varsigma J}$. The polynomial $w^mP(r/w)$ is holomorphic in $|w|<1$ and bounded by
$\max_{|\beta|=r}|P|$ on $|w|=1$. So $|P(\beta_0)|\le\max(1,|\beta_0|/r)^m\max_{|\beta|=r}|P|$, a factor at
most $\max(1,|\beta_0|)^{n_0J}e^{n_0\varsigma J^2}$.

\emph{The weight $\alpha$.} Shrinking $\mathcal A$, we may assume that its length $|\mathcal A|$ is at
most $\pi$. Let $\alpha_0',\dots,\alpha_m'$ be equally spaced on it. Since
$|\alpha_i'-\alpha_j'|\ge\frac2\pi|\mathcal A|\,|i-j|/m$, Lagrange interpolation and $m!\ge(m/e)^m$ give
$|P(\alpha_0)|\le(C_{\mathcal A}(1+|\alpha_0|))^m\max_{\mathcal A}|P|$ for a polynomial $P$ of degree at most
$m$, with $C_{\mathcal A}$ depending only on $|\mathcal A|$.

Combining the three bounds, $\log|E_J(\alpha_0,\beta_0,\varpi)|\le(\frac\Sigma2+\frac{W\varepsilon}2
+n_0\varsigma)J^2+O(J)$ for $|\varpi|\le e^{-\rho J}$. Since $\varsigma$ and $\varepsilon$ are arbitrary,
the theorem follows.
\end{proof}

Theorem~\ref{thm:hard} is \lean{rh_decay}. The weight $\beta$ costs $n_0\varsigma J^2$, the weight $\alpha$
costs $O(J)$, and the neighborhood costs $n_0J\log2$.

For a design, the steps from size $N$ to size $N+1$ form a fixed word,
\begin{equation}\label{eq:word}
 \begin{gathered}
 (n_0-g_0)\times n^+,\quad g_0\times(ng)^+,\quad H_0\times(bC)^+,\\
 (H_0-b_0)\times b^-,\quad(q_0+h_0)\times q^+,\quad h_0\times h^+,
 \end{gathered}
\end{equation}
in this order (\lean{Beta.tuple_next}). For our design the multiplicities are $211$, $21$, $315$, $280$, $27$
and $15$, so $W=869$. Theorem~\ref{thm:hard} applies with $j=N$, $\Det_{j,i}$ the determinant after $i$
steps and $E_j=E_N$. Hypothesis (c) is supplied by the curve of the design.

\section{The curve and the solution of the problem}\label{sec:solve}

The exponents $\Gamma_i$ are computed from an algebraic curve with four sheets, one for each column of the
Riemann--Hilbert problem. This section defines the curve, states that it supplies hypothesis (c), and outlines
the proof. We follow the nonlinear steepest descent method of Deift and Zhou \cite{DeiftZhou93,DKMVZ99}, with
one change: uniqueness and bounds come from compactness, not from a global parametrix.

\subsection{The curve}
Put $\gamma_0=g_0/n_0$ and $\hat a_3=H_0/n_0$. Fix real numbers $u_L<-1<c_b<0<s_1<s_2<1<m_1<m_2$. These
eight points split the real line into the nine open intervals
\[
 I_0=(-\infty,u_L),\ I_1=(u_L,-1),\ I_2=(-1,c_b),\ I_3=(c_b,s_1),\ I_4=(s_1,s_2),
\]
\[
 I_5=(s_2,1),\ I_6=(1,m_1),\ I_7=(m_1,m_2),\ I_8=(m_2,\infty).
\]
Let $\pi_{I_1}=\pi_{I_7}=(1\,3)$, $\pi_{I_3}=\pi_{I_5}=(1\,2)$, $\pi_{I_4}=(1\,2)(3\,4)$, and let $\pi_I$ be
the identity on $I_0,I_2,I_6,I_8$. The interval $I_1$ is the \emph{left row band}, $I_7$ the \emph{right row
band} and $I_4$ the \emph{column band}.

\begin{definition}\label{def:curve}
A \emph{curve} for a design consists of the points above, functions $y_1,\dots,y_4$ on the closed upper
half-plane, functions $g_1,\dots,g_4$ and real constants $l_1,\dots,l_4$, such that:
\begin{enumerate}[label=(C\arabic*),leftmargin=*]
\item Each $y_k$ is holomorphic on $\Im\tau>0$ and extends analytically across every real point other
than $0$ and the eight points $u_L,\dots,m_2$. On each interval $I$, $\overline{y_k(x)}=y_{\pi_I(k)}(x)$.
\item $\Im y_3>0$ on $I_1\cup I_7$ and $\Im y_4>0$ on $I_4$. Moreover $\Re y_2<\Re y_1$ on $I_2$,
$\Re y_3<\Re y_1$ on $I_0\cup I_6$, $\Re y_1<\Re y_3$ on $I_8$, $\Re y_4<\Re y_3$ on $(0,s_1)$ and
$\Re y_3<\Re y_4$ on $I_5$.
\item At $u_L$, $m_1$ and $m_2$ the sheets $y_1,y_3$ meet as $a(\tau)\pm b(\tau)(\tau-e)^{1/2}$ with $a,b$
analytic and $b(e)\ne0$, and $y_2,y_4$ are analytic. The same holds for $y_1,y_2$ at $c_b$ and for $y_3,y_4$
at $s_1$ and $s_2$. At $-1$ the sheets $y_1,y_3$ meet with $(\tau+1)^{-1/2}$ in place of $(\tau+1)^{1/2}$,
and $y_2,y_4$ are analytic.
\item At $0$ the sheets have simple poles with residues $-\hat a_3$, $-\hat a_3$, $0$ and $-b_0/n_0$. At $1$
the sheet $y_3$ is analytic, $y_4$ has residue $-q_0/n_0$, and $y_1,y_2$ have residue $h_0/n_0$ and meet with
$(\tau-1)^{-1/2}$.
\item Each $g_k$ is continuous on the closed upper half-plane and $g_k'=y_k+r_k$ on $\Im\tau>0$, with
\[
 r_{1,2}=\pm\frac{\gamma_0}{\sq}-\frac{h_0/n_0}{\tau-1}+\frac{\hat a_3}{\tau},\quad r_3=0,\quad
 r_4=\frac{b_0/n_0}{\tau}+\frac{q_0/n_0}{\tau-1}.
\]
As $\tau\to\infty$, $g_1-\log\tau\to l_1$, $g_2\to l_2$, $g_3\to l_3$ and
$g_4+\log\tau\to l_4$. Moreover $\sum_kg_k=0$.
\item With the phases
\begin{align*}
 \Phi_{\rm row}(x)&=\Re(g_1-g_3)(x)-\gamma_0\log|z_2(x)|\\
 &\qquad+\tfrac{h_0}{n_0}\log|1-1/x|-\tfrac{n_0+b_0+q_0+g_0}{n_0}\log|x|,\\
 \Phi_{\rm col}(x)&=\Re(g_3-g_4)(x)+\tfrac{b_0}{n_0}\log x+\tfrac{q_0}{n_0}\log(1-x),\\
 \Phi_{\rm lens}(\tau)&=\Re(g_2-g_1)(\tau)+2\gamma_0\log|z_2(\tau)|,
\end{align*}
we have $\Phi_{\rm row}(u_L)=\Phi_{\rm row}(m_2)=0$, $\Phi_{\rm col}(s_1)=0$ and $\Re(g_1-g_2)(c_b)=0$.
\end{enumerate}
\end{definition}

The equation $\Phi_{\rm row}(u_L)=\Phi_{\rm row}(m_2)$ is the \emph{period equation}: the two row bands carry
the same constant.

\begin{definition}\label{def:rate}
The \emph{exponents} of the six steps are
\[
\begin{array}{@{}ll@{\qquad}ll@{}}
 \gamma(n^+)=l_4-l_1+\log2,&&\gamma((ng)^+)=l_4-l_2,\\
 \gamma(b^-)=\Re g_4(0)-l_4,&&\gamma(q^+)=l_4-\Re g_4(1),\\
 \gamma((bC)^+)=\Re g_3(0)-l_3,&&\gamma(h^+)=l_3-\Re g_3(1).
\end{array}
\]
The \emph{rate} of the curve is $\Upsilon=-\frac{n_0}2\sum_m\gamma(m)$, the sum over the letters of the word
\eqref{eq:word} with multiplicity. The \emph{height} is
\begin{multline*}
 \cH(\tau)=n_0\Bigl(-\Re g_4+\max\bigl(\Re g_1-\gamma_0\log|z_2|,\ \Re g_2+\gamma_0\log|z_2|\bigr)\Bigr)\\
 +(h_0+q_0)\log|1-\tau|-(n_0+q_0+g_0+h_0)\log|\tau| .
\end{multline*}
The curve \emph{reaches} $\rho$ if there is a continuous path $\mathbf c\colon[0,1]\to\C$ from a point of
$(0,1)$ to a point of $(-1,0)$, in the upper half-plane for $0<s<1$, with $\cH(\mathbf c(s))<\rho$ for all $s$.
\end{definition}

The rate is the sum of the exponents of one level. The height measures the kernel \eqref{eq:kernel} against
$\mathsf s$ on a loop. The two terms of the maximum come from the first two columns of $Y$, with and without
the first lens.

\begin{proposition}\label{prop:signs}
For a curve of a design:
\begin{enumerate}[label=(\alph*)]
\item $\Phi_{\rm row}=0$ on $I_1\cup I_7$ and $\Phi_{\rm row}<0$ on $I_0\cup I_6\cup I_8$.
\item $\Phi_{\rm col}=0$ on $I_4$ and $\Phi_{\rm col}<0$ on $(0,s_1)\cup I_5$.
\item $\Phi_{\rm lens}=0$ on $[c_b,1]$ and $\Phi_{\rm lens}>0$ on $[-1,c_b)$.
\item There are $x_L<u_L$ and a path in the upper half-plane from $c_b$, leaving it in the direction
$e^{i\pi/3}$, to $x_L$, on which $\Phi_{\rm lens}<0$. Moreover $\Phi_{\rm lens}<-1$ on $(-\infty,x_L]$.
\end{enumerate}
\end{proposition}

\begin{proof}
The logarithmic terms of the phases cancel the terms $r_k$ of (C5), so on the real line
$\Phi_{\rm row}'=\Re(y_1-y_3)$, $\Phi_{\rm col}'=\Re(y_3-y_4)$ and $\Phi_{\rm lens}'=\Re(y_2-y_1)$. On a band
the two sheets in question are complex conjugate by (C1), so the phase is constant, and (C6) makes it zero.
On a gap the two sheets are real and ordered by (C2), and integrating from the end of the adjacent band gives
the strict signs in (a) and (b). For (c), $y_1,y_2$ are conjugate on $[c_b,1]$, and
$\Phi_{\rm lens}'=\Re(y_2-y_1)<0$ on $[-1,c_b)$.

For (d), $\Phi_{\rm lens}$ extends by reflection to a continuous function on $\C\setminus[-1,1]$, harmonic off
the row bands. On a row band $y_2$ is real and $y_1=\overline{y_3}$, so the upper normal derivative is
$-\Im(y_2-y_1)=-\Im y_3<0$, and the Laplacian there is a negative measure. So $\Phi_{\rm lens}$ is
superharmonic. It tends to $-\infty$ at infinity like $-(1-2\gamma_0)\log|\tau|$, and it is nonnegative on
the slit $[-1,1]$. By the minimum principle every component of $\{\Phi_{\rm lens}<0\}$ is unbounded, and the
set is connected, since it contains a neighborhood of infinity. At $c_b$ the function has order
$\frac32$, positive to the left and zero to the right, so a sector around $e^{i\pi/3}$ lies in the negative
set. A path in this set joins it to a point $x_L$ far to the left.
\end{proof}

Proposition~\ref{prop:signs} is \lean{Curve.signs} and \lean{Curve.lens}.

\begin{theorem}\label{thm:solves}
Let a design have a curve that reaches $\rho$. Then for every $\varsigma>0$ there is a closed arc
$\mathcal A$ of positive length on the unit circle such that, for every $\varepsilon>0$, all large $N$, all
$\alpha\in\mathcal A$ and all $|\beta|\le e^{-\varsigma N}$:
\begin{enumerate}[label=(\alph*)]
\item the determinants along the word \eqref{eq:word} at size $N$ are not zero, and the step with letter $m$
multiplies them by at most $e^{(n_0\gamma(m)+\varepsilon)N}$.
\item $E_N(\alpha,\beta,\varpi)\ne0$ for $|\varpi|\le e^{-\rho N}$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:solves} is \lean{curve_solves}. With Theorem~\ref{thm:hard} it gives the following.

\begin{corollary}\label{cor:root}
Let a design have a curve with rate $\Upsilon\ge D$ that reaches $\rho$. Then for every $\varepsilon>0$ and
all large $N$, $|E_N(1,-5,\varpi)|\le e^{-(D-\varepsilon)N^2}$ for $|\varpi|\le e^{-\rho N}$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:hard} applies with $\Gamma_i=n_0\gamma(m_i)$, so that $\frac12\sum\Gamma_i=-\Upsilon\le-D$.
Take $\alpha_0=1$ and $\beta_0=-5$.
\end{proof}

The proof of Corollary~\ref{cor:root} is the first half of \lean{RH.root}, which states the conclusion in the
form of Theorem~\ref{thm:decay}. The rest of this section outlines the proof of Theorem~\ref{thm:solves}. The
formal proof follows the same plan.

\subsection{Uniqueness by compactness}
Let $U_1,\dots,U_m$ be open sets whose union is the Riemann sphere, with $U_m$ a neighborhood of infinity.
On each $U_i$ let $P_i$ be an invertible matrix function with the jumps of the problem. A row solution is then
$v=h_iP_i$ on $U_i$, with $h_i$ holomorphic and $h_i=h_jQ_{ij}$ on $U_i\cap U_j$, where $Q_{ij}=P_jP_i^{-1}$.
So the problem becomes one for holomorphic rows with transition matrices $Q_{ij}$ and no jumps.

\begin{theorem}\label{thm:limit}
Let $\mathcal T$ be a compact space and $Q^\upsilon=(Q^\upsilon_{ij})$, $\upsilon\in\mathcal T$, transition matrices on the
sets $U_i\cap U_j$, bounded uniformly and continuous in $\upsilon$. Suppose that for each $\upsilon$ every row
solution of $Q^\upsilon$ that vanishes at infinity is zero. Let $V_i\subset U_i$ be closed sets whose interiors
still have union the sphere, bounded except $V_m$, which is a neighborhood of infinity. Then there are
$\epsilon_0>0$ and $C_0$ such that every system $Q'$ with $\|Q'_{ij}-Q^\upsilon_{ij}\|\le\epsilon_0$ for some
$\upsilon$ has the same property, and its matrix solutions with value $I$ at infinity satisfy
$\|H_i\|\le C_0$ and $\|H_i^{-1}\|\le C_0$ on $V_i$.
\end{theorem}

\begin{proof}
Suppose uniqueness or the bound fails for a sequence $Q^\nu$ close to $Q^{\upsilon_\nu}$. By compactness we
may assume that $\upsilon_\nu\to\upsilon$, so $Q^\nu\to Q^\upsilon$. Scale the offending rows so that their
maximum over the sets $V_i$ is $1$. Since every point lies in the interior of some $V_i$, the transition
relations bound them on compact subsets of every $U_i$. By Montel's theorem a subsequence converges locally
uniformly. The limit is a row solution for $Q^\upsilon$ that vanishes at infinity. It is not zero: near
infinity the rows are $O(1/|\tau|)$, so the maxima are attained at points that stay bounded. This
contradicts the hypothesis. For the inverse, suppose that $c_\nu H_\nu(\tau_\nu)\to0$ with $|c_\nu|=1$. In
the limit $cH(\tau_0)=0$, and $cH(\tau)/(\tau-\tau_0)$ is a row solution that vanishes at infinity.
\end{proof}

Theorem~\ref{thm:limit} is \lean{limit}. It replaces the construction of a global parametrix and the error
analysis by a small-norm problem.

\subsection{The local solutions}
We normalize the problem with the curve. Put $\mathcal G=\operatorname{diag}(g_1,\dots,g_4)$ and
$\mathcal L_\infty=\operatorname{diag}(l_1,\dots,l_4)$, extended to the lower half-plane by
reflection, and consider $S=e^{n\mathcal L_\infty}Y\mathcal P e^{-n\mathcal G}$, where $\mathcal P$ is a product of
lens factors. Proposition~\ref{prop:signs} makes the jumps of $S$ exponentially close to constant matrices away
from the branch points and $0,\pm1$. The first lens lies inside the path of Proposition~\ref{prop:signs}(d)
and its reflection, with factor $I+z_2^{2g}E_{21}$. To its right we use $I+\beta z_2^{2g}E_{21}$ and no second
lens. Its error is $O(|\beta|e^{c'N})$ for any fixed $c'>0$, which is small for $|\beta|\le e^{-\varsigma N}$.
This is where small $\beta$ removes the crossing point. Thin lenses open the three bands, on which the phases
of Proposition~\ref{prop:signs}(a),(b) have positive normal derivative. Around each simple branch point we take
the Airy solution, and around $-1$ an elementary Bessel solution.

\begin{lemma}\label{lem:airy}
There are entire matrix functions $\Psi,\Psi'$ with $\Psi=\Psi'\begin{psmallmatrix}1&1\\0&1\end{psmallmatrix}$,
$\Psi(\zeta)$ invertible, and invertible constant matrices $M,M'$, such that for every $0<\vartheta_0<\pi/2$
\[
 \zeta^{\sigma_3/4}\,\Psi(\zeta)\,e^{\frac23\zeta^{3/2}\sigma_3}\to M,\qquad
 \zeta^{\sigma_3/4}\,\Psi(\zeta)\begin{psmallmatrix}1&0\\-1&1\end{psmallmatrix}e^{\frac23\zeta^{3/2}\sigma_3}\to M
\]
as $\zeta\to\infty$ with $0\le\arg\zeta\le\pi-\vartheta_0$, respectively
$\frac\pi3+\vartheta_0\le\arg\zeta\le\pi$, and similarly for $\Psi'$ in the lower half-plane. Here
$\sigma_3=\operatorname{diag}(1,-1)$.
\end{lemma}

$\Psi$ is built from the Airy function and its rotations, as in \cite{DKMVZ99}. This is \lean{airy}.

\begin{lemma}\label{lem:bessel}
Let $\Psi_0(s)=\begin{psmallmatrix}\cosh2s&e^{-2s}/s\\ s\sinh2s&-e^{-2s}\end{psmallmatrix}$. For $s\ne0$,
$\Psi_0(s)=\Psi_0(-s)\begin{psmallmatrix}1&2/s\\0&1\end{psmallmatrix}$, $\det\Psi_0(s)=-1$, and
\[
 \begin{pmatrix}1&0\\0&s^{-1}\end{pmatrix}\Psi_0(s)\begin{pmatrix}1&0\\-s/2&1\end{pmatrix}
 \begin{pmatrix}e^{-2s}&0\\0&se^{2s}\end{pmatrix}=\begin{pmatrix}1/2&1\\1/2&-1\end{pmatrix}.
\]
\end{lemma}

These are the Bessel functions of order $\pm\frac12$, which are elementary. They describe the hard edge at
$-1$, where the row weight has the singularity $(\tau+1)^{-1/2}$ \cite{KMVV04}. Here $s$ is the square root of
a local coordinate. The lemma is checked by computation (\lean{hardEdge}).

The transition matrices between these local solutions depend on $N$ only through phases of modulus one, such as
$e^{in\Im g_k}$ on the bands. Along any sequence of sizes they have convergent subsequences, whose limits are
the transitions of a \emph{limit problem}.

\subsection{The limit problem}
A \emph{solution of the limit problem} is a row $(f_1,\dots,f_4)$ of functions holomorphic off $\R$, such
that across each interval $I$, $f_k$ from above continues $w_{I,k}f_{\pi_I(k)}$ from below, with weights
$w_{I,k}$ analytic and zero-free on $I$. The product of the four weights on each interval is a constant of
modulus one. Near the special points $|f_k(\tau)|\le C_0|\tau-e|^{o_k}$, with orders
\[
 (o_1,\dots,o_4)=\begin{cases}
 (-\frac14,0,-\frac14,0)&\text{at }u_L,m_1,m_2,\\
 (-\frac14,-\frac14,0,0)&\text{at }c_b,\\
 (0,0,-\frac14,-\frac14)&\text{at }s_1,s_2,\\
 (0,\frac12,-\frac12,0)&\text{at }-1,\\
 (0,0,0,0)&\text{at }1,
 \end{cases}
\]
and at infinity $|f_k(\tau)|\le C_0|\tau|^{o_k}$ with orders $(\iota-1,0,-1,-\iota-1)$ for an integer $\iota$.

\begin{theorem}\label{thm:vanishing}
Let $f$ and $f'$ be nonzero solutions of the limit problem with the same $\iota$, with weights $w$ and
$w'=uw$, where the $u_{I,k}$
are constants of modulus one. Suppose that $u_{I_1,1}=u_{I_1,3}=1$ on the left row band, and
$u_{I_7,1}=\alpha^{-1}$, $u_{I_7,3}=\alpha$ on the right row band. Then $\alpha=1$.
\end{theorem}

\begin{proof}
\emph{Step 1: the product.} Let $\mathcal F=f_1f_2f_3f_4$. Across each interval $\mathcal F$ is multiplied by
a constant of modulus one. So $\log|\mathcal F|$ is continuous across the intervals and subharmonic off the
branch points and $\pm1$. The orders allowed add up to $-\frac12$ at each of the six simple branch points, to
$0$ at $\pm1$, and to $-3$ at infinity. No entry of $f$ vanishes identically. If $f_k\equiv0$ in one
half-plane, the jump relations give $f_{\pi_I(k)}\equiv0$ in the other for every interval $I$. Since the
identity, $(1\,2)$, $(1\,3)$ and $(1\,2)(3\,4)$ occur among the $\pi_I$, and these generate a transitive
group on the four sheets, all entries would vanish. So
$\mathcal F\not\equiv0$. Let $\phi=\log|\mathcal F|+\frac12\sum_e\log|\tau-e|$, the sum over the six simple
branch points. Then $\phi$ is bounded above near each finite point, so it extends to a subharmonic function on
$\C$. At infinity $\phi\le-3\log|\tau|+3\log|\tau|+O(1)$. A subharmonic function on $\C$ that is bounded above
is constant. Hence $\mathcal F$ has no zeros, and each $f_k$ has exactly the order allowed at every point.

\emph{Step 2: the ratios.} Put $r_k=f_k/f'_k$. By Step 1 each $r_k$ is holomorphic, zero-free and bounded off
$\R$. Across an interval the $r_k$ are permuted by $\pi_I$ and multiplied by constants of modulus one. So
$\max_k|r_k|$ is continuous on $\C$, subharmonic and bounded, hence constant, equal to some $c>0$. The four
closed sets $\{|r_k|=c\}$ have the upper half-plane as their union, so by Baire's theorem one of them has interior. That
$r_k$ is constant by the maximum principle. Its continuation across an interval is another $r_{k'}$, which
then has modulus $c$ on an open set and is constant too. The permutations $(1\,2)$, $(1\,3)$ and $(1\,2)(3\,4)$
generate a transitive group on the four sheets. So every $r_k$ is constant in each half-plane.

\emph{Step 3: the bands.} On the left row band $r_1$ from above equals $r_3$ from below. On the right row band
$r_1$ from above equals $\alpha\,r_3$ from below. Since the $r_k$ are nonzero constants, $\alpha=1$.
\end{proof}

Theorem~\ref{thm:vanishing} is \lean{limit_zero}. In the formal proof, the constants on the row bands depend
only on the position in the word and on the parity of $N$. So only finitely many limit problems differ on the
bands, and for each at most one $\alpha$ on the unit circle admits a nonzero solution. We take for
$\mathcal A$ a closed arc that avoids these values. Theorem~\ref{thm:limit}, with $\mathcal T$ the compact set of
phases, then gives matrix solutions for all large $N$, bounded with their inverses on compact sets away from
the special points, uniformly in $\alpha\in\mathcal A$ and $|\beta|\le e^{-\varsigma N}$.

\subsection{From the solution to the bounds}
Undoing the normalization, the entries of Proposition~\ref{prop:steps} are $e^{nl_k}$ times bounded
quantities, with the $g$-functions and constants of Definition~\ref{def:rate}. This gives part (a) of
Theorem~\ref{thm:solves}. For part (b) we take the path of Definition~\ref{def:rate} and its reflection as the
loop of Lemma~\ref{lem:disc}. Since $\cH<\rho$ on the compact path, we may first replace it by a nearby
polygonal path with the same end points on which still $\cH<\rho$. This path is Lipschitz. By
\eqref{eq:kernel}, $|\cK(\xi,\xi')|\le\Xi_1(\xi)\Xi_2(\xi')$ with $\log(\Xi_1\Xi_2|\mathsf s|)=N(\cH+o(1))$ on
the loop. So the hypothesis of Lemma~\ref{lem:disc} holds for $|\varpi|\le e^{-\rho N}$ and $N$ large. These
two steps are \lean{Solves.curve_solves_from_estimates}.

\section{The curve of the design}\label{sec:g239}

We apply Sections~\ref{sec:rh}--\ref{sec:solve} to the integer design $(232,35,12,21,15)$. This section
constructs its curve and proves its two numbers.

\begin{theorem}\label{thm:g239-curve}
The integer design $(232,35,12,21,15)$ has a curve with rate $\Upsilon\ge16\cdot6519.75127$ that reaches
$4\cdot265.483$.
\end{theorem}

This is \lean{g239_curve}. A size $m$ of the integer design is the size $N=4m$ of our design. So the rate and
the exponent become $\Upsilon/16$ and $265.483$ per unit of $N$. With Corollary~\ref{cor:root} and
Proposition~\ref{prop:catalan-E}, Theorem~\ref{thm:g239-curve} proves the following.

\begin{theorem}\label{thm:decay}
For every $\varepsilon>0$ and all large $N$ divisible by $4$,
\[
 |\Delta_N(x)|\le e^{-(D-\varepsilon)N^2}\qquad\text{whenever $x$ is real and }|x-G|\le e^{-(\rho+\varepsilon)N},
\]
with $D=6519.75127$ and $\rho=265.483$. The same bound holds for complex $x$.
\end{theorem}

Theorem~\ref{thm:decay} is \lean{g239_decay}.

\subsection{The quartic}
Put
\begin{gather*}
 \hat a_1=\frac{b_0+q_0+2g_0}{n_0},\quad \hat a_2=\frac{2h_0}{n_0},\quad \hat a_3=\frac{H_0}{n_0},\\
 \hat b_1=\frac{b_0}{n_0},\quad \hat b_2=\frac{q_0}{n_0},\quad\bar b=1+\hat b_1+\hat b_2 .
\end{gather*}
The sheets are the four roots $y$ of
\[
 \mathsf Q(y,\tau)=y^4-\mathsf e_1y^3+\mathsf e_2y^2-\mathsf e_3y+\mathsf e_4=0,
\]
with
\begin{gather*}
 \mathsf e_1=\frac{\hat a_2-\hat b_2}{\tau-1}-\frac{2\hat a_3+\hat b_1}{\tau},\qquad
 \mathsf e_2=\frac{\mathsf N_2}{\tau^2(\tau-1)^2(\tau+1)},\\
 \mathsf e_3=\frac{\mathsf N_3}{\tau^3(\tau-1)^3(\tau+1)},\qquad
 \mathsf e_4=\frac{\mathsf N_4}{\tau^3(\tau-1)^3(\tau+1)},
\end{gather*}
and polynomials $\mathsf N_2,\mathsf N_3,\mathsf N_4$ of degrees $3$, $4$ and $2$. The residues in (C4) and the
behavior at infinity fix six of their coefficients:
\begin{gather*}
 \mathsf N_2(0)=\hat a_3^2+2\hat a_3\hat b_1,\quad[\tau^3]\mathsf N_2=2\hat a_1\bar b+\bar b^2,\quad
 \mathsf N_2(1)=\tfrac12\hat a_2^2-2\hat a_2\hat b_2,\\
 \mathsf N_3(0)=\hat a_3^2\hat b_1,\quad[\tau^4]\mathsf N_3=-\hat a_1\bar b^2,\quad
 \mathsf N_3(1)=-\tfrac12\hat a_2^2\hat b_2 .
\end{gather*}
Two further linear equations fix $\mathsf N_4(0)$ and $[\tau^2]\mathsf N_4$. Four coefficients remain free. Put
$\widetilde{\mathsf Q}=\tau^3(\tau-1)^3(\tau+1)\mathsf Q$, a polynomial. The curve has a real node
$c_a\in(s_1,s_2)$ and a nonreal node $\tau_*$ with $\Im\tau_*>0$, where
$\widetilde{\mathsf Q}=\partial_y\widetilde{\mathsf Q}=\partial_\tau\widetilde{\mathsf Q}=0$. These are nine
real equations for the four coefficients and the coordinates of the two nodes, ten real unknowns. The tenth is
the period equation, $\Re\int(y_3-y_1)\,d\tau=0$ from a point of $I_1$ to a point of $I_7$ through the upper
half-plane. The nodes are ordinary double points, not branch points. At $c_a$ the two tangents are complex conjugate. With the six simple branch points and the
ramification at $\pm1$ the curve has genus one. The genus is not used in the proof.

\subsection{Existence}
We take one free coefficient as a parameter on a short interval. On it the nine algebraic equations have a
continuous family of solutions, by the Krawczyk form of Newton's method: an approximate inverse of the
$9\times9$ Jacobian, a uniform contraction on one box, and strict inclusion, all checked in exact integer
arithmetic. The period is continuous along the family and has opposite signs at two interior points, so it
vanishes at some parameter.

After the known pole factors are removed, the discriminant of $\mathsf Q$ in $y$ has degree at most $12$. Six
simple real zeros, found in disjoint rational brackets, and the three nodes, each counted twice, exhaust this
degree. So there are no other branch points. Sturm sequences of the quartic in $y$ count its real roots at
fixed $\tau$, and the count is constant on each interval of the real line without zeros of the discriminant.
This gives the reality and order of the sheets required by (C1) and (C2). Three algebraic sign conditions at
double roots fix which pairs of sheets meet at $u_L$, $c_b$ and $m_2$. The sheets on the upper half-plane are
defined by analytic continuation, and the $g$-functions by integration of the differentials in (C5).

\subsection{The rate}
The rate is a linear combination of the constants $l_k$ and of $\Re g_3(0)$, $\Re g_3(1)$,
$\Re g_4(0)$ and $\Re g_4(1)$. Each is a regularized integral of one sheet along a path from infinity, and
\[
 \Upsilon=6322\log2+\frac{55007}2\log5+116\sum_{i=1}^9\mathsf c_i\mathcal J_i,
\]
with integers $\mathsf c_i$, the multiplicities of the word with signs. The $\mathcal J_i$ are integrals along
the paths $\tau(s)=\tau_0+\frac{5i}4\bigl(\frac{1-s}s\bigr)^{\mathsf p}$, $0<s\le1$. These run from infinity to
$\tau_0\in\{-2,\frac12,0,1\}$, with $\mathsf p\in\{1,2,4\}$ depending on the end point. Each integral is
certified by one polynomial approximation of the sheet along the whole path, and the following lemma.

\begin{lemma}\label{lem:quartic}
Let $\mathsf Q_x(Y)$ be a quartic with coefficients continuous on a compact interval $\mathcal I$, and $v$
continuous on $\mathcal I$. Let $A_0=\mathsf Q_x(v)$, $A_1=\mathsf Q_x'(v)$, $A_2=\mathsf Q_x''(v)/2$,
$A_3=\mathsf Q_x'''(v)/6$ and $A_4$ the leading coefficient. Suppose that $A_1\ne0$ and, uniformly on
$\mathcal I$,
\[
 \frac{2|A_2|r+3|A_3|r^2+4|A_4|r^3}{|A_1|}\le\Theta<1,\qquad\frac{|A_0|}{|A_1|}\le(1-\Theta)r .
\]
Then $\mathsf Q_x$ has a unique root $y(x)$ with $|y(x)-v(x)|\le r$. It is continuous, and
$|y(x)-v(x)|\le|A_0|/(|A_1|(1-\Theta))$.
\end{lemma}

\begin{proof}
The roots in the disc are the fixed points of $u\mapsto-(A_0+A_2u^2+A_3u^3+A_4u^4)/A_1$, by the Taylor
identity. Since $|u^j-z^j|\le jr^{j-1}|u-z|$ on the disc, this map is a $\Theta$-contraction of the disc into
itself. The contraction mapping theorem gives the root and the bound, and comparing the fixed points at two
parameters gives continuity.
\end{proof}

The formal proof applies the lemma to $\mathsf Q_x$ multiplied by an approximate inverse of $\mathsf Q_x'(v)$.
A root given by Lemma~\ref{lem:quartic} agrees with a sheet on the whole interval as soon as it agrees with the
sheet at one point, because both are continuous and the root in the disc is unique. The integral of the sheet
then differs from that of $v$ by at most the length times the bound of the lemma. The quantities
$|A_0|,\dots,|A_4|$ are bounded by sums of absolute values of Chebyshev coefficients. Thus each integral needs
one polynomial identity and one bound on the whole path. The result is $\Upsilon\ge16\cdot6519.75127$.
Numerically $\Upsilon/16=6519.7512803\ldots$, a margin of about $1.0\cdot10^{-5}$.

\subsection{The path}
The height is the maximum of two harmonic functions $\cH_1$ and $\cH_2$, the two terms of the maximum in
Definition~\ref{def:rate}. At the nonreal node the sheets $y_1$ and $y_4$ cross, and the formal proof
identifies this pair. The logarithmic terms of $\cH_1$ cancel the terms $r_1$ and $r_4$ of (C5). So $\cH_1$
is the real part of a primitive of $n_0(y_1-y_4)$, and $\tau_*$ is a saddle point of $\cH_1$. We use the cubic
path
\[
 \tau(s)=\tfrac12+\bigl(4\tau_*-\tfrac14+\tfrac{11}5i\bigr)s+\bigl(-4\tau_*-\tfrac95-\tfrac{33}5i\bigr)s^2
 +\bigl(\tfrac35+\tfrac{22}5i\bigr)s^3,\qquad0\le s\le1 .
\]
It runs from $\frac12$ through $\tau_*=\tau(\frac12)$ to $-\frac{19}{20}$, and
$\Im\tau(s)=s(1-s)\bigl(4\Im\tau_*+\frac{11}5-\frac{22}5s\bigr)$ is positive for $0<s<1$ because
$\Im\tau_*>\frac{11}{20}$. Let $y_*$ be the common value of $y_1$ and $y_4$ at $\tau_*$, and substitute
$y=y_*+(s-\frac12)u$ in $\widetilde{\mathsf Q}(y,\tau(s))$. The node equations make the result divisible by
$(s-\frac12)^2$. The quotient is a quartic in $u$ whose two roots for the crossing sheets are distinct at
$s=\frac12$, given by the tangents of the node. Lemma~\ref{lem:quartic} applies to it on the whole path. So
$\cH_1(\tau(s))-\cH_1(\tau_*)$ is approximated by a polynomial with a double zero at $s=\frac12$. One positivity
check of a polynomial in Bernstein form, of degree $256$, after division by $(s-\frac12)^2$, shows
$\cH_1(\tau(s))\le\cH_1(\tau_*)$ on the whole path. A second check shows $\cH_2(\tau(s))<\cH_1(\tau_*)$. At the
node
\[
 \cH_1(\tau_*)<4\cdot265.483,\qquad \cH_2(\tau_*)-\cH_1(\tau_*)\le-65.6 .
\]
So the curve reaches $4\cdot265.483$. Numerically $\cH_1(\tau_*)/4=265.4829952\ldots$, a margin of about
$4.8\cdot10^{-6}$. No subdivision of the path is used.

\section{Formal verification}\label{sec:formal}

Theorem~\ref{thm:main} is formalized in Lean~4 \cite{Lean4} (toolchain \texttt{v4.37.0-rc1}) with Mathlib
\cite{Mathlib}, on top of OpenAI's formalization of the irrationality of $G$ \cite{OpenAI2026}, in the
repository
\begin{center}
\FormalizationLink
\end{center}
in the folder \texttt{lean-4.37}, a Lake project that builds on its own. The public statement is
\lean{CatalanBelow239.catalan_irrationalityMeasure}, with $G$ written as its series. It is stated in the
file \texttt{ChallengeCatalan.lean} and proved in the file \texttt{SolutionCatalan.lean}. The theorem \lean{CatalanCore.Uniform.Root.G239.catalan_measure} in
\lean{CatalanCore/Uniform/Root/G239/Decay.lean} states that for all sufficiently large natural numbers $q$ and
all integers $p$,
\[
 q^{-238.9791}<|G-p/q|,
\]
where $G$ is OpenAI's definition of Catalan's constant. The command \texttt{\#print axioms} reports only
\lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. Everything in this statement is formally
proved. The formal proof does not use the decimal expansions of $\Lambda$, of the rate and of the maximum on
the path given in this paper. It uses the rational bounds of Table~\ref{tab:constants}.

The formal statements use the same normalization, with $58$ rows per unit of $N$ and $N$ divisible by $4$.
They number sheets and matrix entries from $0$. The main components have the following names.
\begin{itemize}[leftmargin=*]\raggedright
\item Theorem~\ref{thm:den}: the content theorem of the construction in
\lean{CatalanCore/Uniform/Content/Generic/UR}, with the law \lean{betaLaw}, the corank bounds
\lean{betaLawGain_le_corank}, the value \lean{g239_value} and the bound \lean{g239_hv}.
\item Section~\ref{sec:nv}: \lean{det_pencilRes}, \lean{charts_of_integral_pencil},
\lean{rootFree_iff_frobenius_fixedPointFree}, \lean{frobenius_primes_in_relative_window}, and
Theorem~\ref{thm:nv}, \lean{g239_nvWindow_final}.
\item Proposition~\ref{prop:criterion}: \lean{beta_design_measure}.
\item Proposition~\ref{prop:catalan-E}: \lean{Beta.eval_deltaPoly_eq}, \lean{Beta.E_poly}. The word:
\lean{Beta.tuple_next}. Propositions~\ref{prop:rh} and \ref{prop:steps}, \eqref{eq:kernel} and
Lemma~\ref{lem:disc}: \lean{Beta.exists_row}, \lean{Beta.exists_sol}, \lean{Beta.step_eq},
\lean{Beta.kernel_eq}, \lean{Beta.disc}.
\item Theorem~\ref{thm:hard}: \lean{rh_decay}. Corollary~\ref{cor:root}: \lean{RH.root}.
Theorem~\ref{thm:solves}: \lean{curve_solves}. Definitions~\ref{def:curve} and \ref{def:rate}: \lean{Curve},
\lean{Curve.rate}, \lean{Curve.Reaches}. Proposition~\ref{prop:signs}: \lean{Curve.signs}, \lean{Curve.lens}.
Theorem~\ref{thm:limit}: \lean{limit}. Lemmas~\ref{lem:airy} and \ref{lem:bessel}: \lean{airy},
\lean{hardEdge}. Theorem~\ref{thm:vanishing}: \lean{limit_zero}.
\item Theorem~\ref{thm:g239-curve}: \lean{g239_curve}, from \lean{selectedCurve_rate} and
\lean{selectedCurve_reaches}. Theorem~\ref{thm:decay}: \lean{g239_decay}.
\end{itemize}
The prime number theorem is taken from the PNT+ project \cite{PNTPlus}, through OpenAI's repository
\cite{OpenAI2026}.

The formalization uses the Tau Ceti library \cite{TauCeti} at a pinned revision in two ways. It carries
verbatim copies of selected Tau Ceti declarations, with their statements, proofs and copyright notices unchanged. Among them are the Chebotarev
density theorem with its number-field prerequisites, used in Section~\ref{sec:nv}, Sturm's theorem and results
on planar separation used for the curve, mean-value properties of harmonic functions, Stirling's formula for
the Gamma function, and the definition of the Airy function and its differential equation. Finally, some proofs are adapted from Tau Ceti, among them Montel's theorem in the form
used for Theorem~\ref{thm:limit} and the maximum principle for subharmonic functions used for
Theorem~\ref{thm:vanishing}. The asymptotic estimates for the Airy function in Lemma~\ref{lem:airy} are our
own. The file \texttt{TAU-CETI.md} in that folder lists every carried and adapted file.

The paper differs from the formal proof in the following points. Section~\ref{sec:den} clears denominators
of values at integers and then uses $(dN)!$, as in \cite{Litsey2026}. The formal proof bounds the valuations
of the coefficients directly. Section~\ref{sec:den} also describes the corank bound and its integral at the level of densities, and the
formal proof works with the integer bound at each prime. Section~\ref{sec:solve} outlines the proof of
Theorem~\ref{thm:solves} and does not reproduce the lenses and local solutions in full. The formal proof
carries them out.

\section*{Use of artificial intelligence}
The author posed the problem, directed the work and is responsible for the paper. The proofs, the
formalization and the text were produced with the AI systems Claude Opus~5.5, Claude Sonnet~5.5, Claude
Haiku~5.5 and Claude Fable~5.2 (Anthropic), running in Claude Code, and GPT-6.1 Sol, GPT-6.2 Sol and GPT-6.2
Astra (OpenAI), running in Codex. The Lean
development builds on OpenAI's formal proof that Catalan's constant is irrational.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}